\documentclass[11pt,a4paper]{article}
\usepackage[left=26mm,right=26mm,top=23mm,bottom=25mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{23,62,96}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={Stability and superlinear savings for one-sided anonymous slips},
  pdfauthor={Zhihan Wang},pdfsubject={Extremal combinatorics and local communication},
  pdfkeywords={anonymous slips, Hamiltonian cycles, hypergraph matchings, Lean}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\cmin}{c_{\rightarrow}}
\newcommand{\rmin}{r_{\rightarrow}}
\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}
\newcommand{\pair}[2]{\{#1,#2\}}
\newcommand{\arcs}[1]{#1^{\ne}}
\newcommand{\pr}[1]{\pi_{#1}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\lit}[1]{{\small\texttt{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\title{Stability and superlinear savings for\\one-sided anonymous slips}
\author{Zhihan Wang}
\date{}

\begin{document}
\maketitle
\begin{abstract}
In a circle or a row, each of $n$ named players sees their neighbours,
writes one symbol and learns the multiset of all symbols. How many
symbols are needed for everyone to recover the seating? We study
writing rules that use only the player's own name and the right
neighbour, with a separate rule at the right end of a row. In both
settings the minimum is
$\binom n2-\Delta(n)$, with $c n^{4/3}\le \Delta(n)\le C n^{5/3}$
for absolute positive constants $c,C$ and all sufficiently large $n$.
For any winning rule with at most $\binom n2$ symbols, all but
$O(n^{5/3})$ off-diagonal entries of the right-neighbour table belong
to symbol classes consisting of a pair and its reversal. To bound
the alphabet from below we complete two partial permutations
simultaneously and count matchings with prescribed projections.
To save symbols we redirect selected edge labels, then recover the
original edges by solving a small linear system.
A deterministic polynomial-time construction saves
$\Omega(n\log n/\log\log n)$ symbols. We characterize feasible writing
directions on a circle and prove monotonicity under removal of a
player for the one-sided rules. The matching estimate also bounds the
number of edges of a linear $r$-uniform hypergraph without two
vertex-disjoint $2$-regular subhypergraphs by
$512r^3 n^{2-1/(r-1)}$ for $r\ge4$ and $n$ vertices.
The main finite inequalities and structural results are
formalized in Lean~4.
\end{abstract}

\section{The problem and the bounds}\label{sec:intro}

Suppose every player writes the unordered pair formed by their own
name and the name on their right. On a circle the public multiset
then gives the entire undirected cycle. A single known right neighbour
orients it. This protocol of Khovanova and Knop~\cite[Theorem~3]{KK}
uses $E_n=\binom n2$ symbols. One can already save $n-1$ of them.
Fix a name $v$ and send all pairs incident with $v$ to a single
existing label off $v$. Subtract two copies of that label. The ends
of the remaining path are exactly the neighbours of $v$.
Can one save \emph{superlinearly} many symbols? Conversely, can one
save a fixed fraction of $E_n$?

\paragraph{Model.}
There are $n\ge3$ distinct names in a set $V$. Seats have no labels.
Each player knows their own name, knows which neighbours are present,
and distinguishes left from right. Rules are deterministic and agreed
in advance. Every player writes one symbol simultaneously. The only
public information is the histogram of these symbols. A decoder may use
the full local view, including both neighbours when present.

A circle is an $n$-cycle $p$ on $V$. Thus $p(x)$ is the right neighbour
of $x$. We identify rotations and distinguish the two orientations.
A \emph{right-writing} rule is a table $f\colon V^2\to [k]$.
Only off-diagonal entries are used. The report is
\[
 H_f(p)(j)=\bigl|\{x\in V:f(x,p(x))=j\}\bigr|.
\]
Success means that for any two tours $p,q$ and any $o\in V$,
\begin{equation}\label{eq:win}
 H_f(p)=H_f(q),\quad p(o)=q(o),\quad p^{-1}(o)=q^{-1}(o)
 \quad\Longrightarrow\quad p=q .
\end{equation}
Indeed, the data on the left are precisely the observations of $o$.
Write $\cmin(n)$ for the minimum $k$. Asymmetry is allowed, so
$f(x,y)$ and $f(y,x)$ may differ.

A row is obtained by deleting the arrow $\ell\to p(\ell)$ of a tour.
It starts at $p(\ell)$ and ends at $\ell$. Every $x\ne\ell$ writes
$f(x,p(x))$, including the first player. The last player writes
$g(\ell,p^{-1}(\ell))$ from a separate table with the same alphabet.
An endpoint knows which of its two neighbours is absent.
The row minimum $\rmin(n)$ requires the report and each individual
view to determine $(p,\ell)$. In particular, the row protocol of
\cite[Theorem~3]{KK} is allowed, so both minima are at most $E_n$.

\begin{theorem}\label{th:main}
Put $\Delta_C(n)=E_n-\cmin(n)$ and $\Delta_R(n)=E_n-\rmin(n)$.
Then
\begin{align*}
 n^{4/3}/300 &\le \Delta_C(n)\le 98305\,n^{5/3} &&(n\ge193),\\
 n^{4/3}/100 &\le \Delta_R(n)\le 98305\,n^{5/3} &&(n\ge2\,655\,936).
\end{align*}
The constructions use a symmetric $f$. On the row they recover the
order from the report alone. The numerical constants are not optimized.
\end{theorem}

For $W\subseteq V$ let $\arcs W=\{(x,y)\in W^2:x\ne y\}$.
Call $(x,y)\in\arcs W$ \emph{exceptional} if its entire symbol class in
$\arcs W$ differs from $\{(x,y),(y,x)\}$. Let $D_W(f)$ count these
entries. This counts both singleton classes and entries in larger
classes, as well as pairs of unrelated arrows with the same symbol.

\begin{theorem}[Stability]\label{th:stability}
For every successful right-writing table on a circle, and for the
table $f$ of every successful row rule $(f,g)$, there is an integer
$0\le m\le 98304(n-1)^{5/3}$ such that
\[
 E_n\le k+n-1+m,\qquad
 2E_n+D_V(f)\le 2k+8(n-1)+6m .
\]
Consequently, if $k\le E_n+o(n^2)$, all but $o(n^2)$ entries form
exact reversal pairs.
\end{theorem}

\paragraph{Scope.}
Khovanova and Knop~\cite[Proposition~2, Corollary~4 and Question~13]{KK}
allow both neighbours in the writing rule. Their general bounds have
leading constants $e^{-2}$ and $1/2$. Theorem~\ref{th:main} determines
the leading constant for the one-sided class. Its constructions give
a lower-order improvement on the upper bound for all four models of
\cite{KK}, since players can ignore seat labels when writing and a
known seat fixes the rotation on a labelled circle. The lower bound
on the alphabet needs a restriction on the writers. In
Section~\ref{sec:sides} we allow each name to choose its own side
in advance and even allow $o(n)$ two-sided writers. We also treat
Question~14 of~\cite{KK} on removal of a player within our class.
The five-player problem about auxiliary seat information studied
in~\cite{Wang} is separate.

\paragraph{Techniques.}
We give the constructions, a decoding algorithm and a uniform variant
with smaller savings in Theorem~\ref{th:uniform}.
The converse uses exchanges of equally coloured arrows. The sign of a
permutation limits which exchanges can be completed to tours. Counting
matchings with the same vertex set goes back at least to Mubayi and
Verstra\"ete~\cite{MV}. Dellamonica et al.~\cite[Section~3]{DH}
credit the underlying symmetric-difference observation to Lov\'asz.
Janzer, Sudakov and Tomon~\cite[Section~5]{JST} use unbalanced parts
and matching counts for regular subgraphs of linear hypergraphs.
For $4$-uniform linear hypergraphs and degree two, their bounds
involve the same powers $4/3$ and $5/3$ (up to a logarithmic factor
in the upper bound). Their theorem does not directly supply the
exchanges we need. Our quadruples can share two positions or repeat
a value within a quadruple. A single collision between matchings on the same
four projections may give an odd exchange, harmless on its own. We therefore bound families in which the supports of all
such collisions intersect pairwise. In the other direction,
Corollary~\ref{cor:regular} applies our bound to the hypergraph problem. The construction also uses an
unbalanced array, with a condition on \emph{containment} of three
projections. We prove the estimates below from scratch.

\newpage
\section{Saving symbols by changing edge labels}\label{sec:upper}

Choose disjoint blocks $A,B,C,D$ of sizes $t,N,N,N$, where $t,N\ge1$
and $t+3N\le n$. Identify each of $B,C,D$ with a separate copy of
$[N]$. Other names may be present. A cell $i=(a,b)\in I=A\times B$
indexes an edge $u_i=\pair ab$. A table $r\colon I\to C\times D$
specifies a target edge $v_i=\pair{c_i}{d_i}$, where
$r(i)=(c_i,d_i)$. Write $\pr A,\pr B,\pr C,\pr D$ for the four maps
taking $i$ to $a,b,c_i,d_i$, respectively. We use the same notation
for images of sets.

Every unordered pair starts with its own label. For each $i$, change
the label of $u_i$ to the label of $v_i$. There is no restriction on
how many cells may have the same target. A set $K\subseteq I$ of
\emph{protected} cells may retain their old labels. The number of
edge labels is then $E_n-tN+|K|$. Both orientations of an edge send
the same symbol.

\subsection{Two projection conditions}

Call $(S,T)$ a test if $S,T\subseteq I$ are disjoint and
$1\le |S|=|T|\le2t$. The circle condition forbids any test satisfying
\begin{equation}\label{eq:scatter}
 \pr j(T)\subseteq\pr j(S) \qquad(j=B,C,D).
\end{equation}
For a row we use the following stronger condition on unprotected
cells. For every $w\in[N]$ there must be no test with $T\cap K=\varnothing$
and
\begin{equation}\label{eq:guard}
 \pr j(T)\subseteq\pr j(S)\cup\{w\}\qquad(j=B,C,D).
\end{equation}
Here $w$ denotes its copy in each block. The set $S$ may meet $K$.
The same index in all three blocks suffices for handling an unknown
endpoint.

\begin{lemma}\label{lem:random}
If $N\ge64t^3$, there is a table satisfying the circle condition.
If $N\ge512t^3$, there are a table and a set $K$ with $|K|\le N$
satisfying the row condition.
\end{lemma}

\begin{proof}
Choose the two target coordinates of each cell independently and
uniformly. Fix a size $s$ between $1$ and $2t$. For the circle, choose
$S$ first. The $B$ condition confines $T$ to at most $ts$ cells. For
fixed disjoint $S,T$, expose the targets of $S$. Each of the $s$
targets of $T$ must hit two sets of size at most $s$. The expected
number of offending tests of size $s$ is therefore at most
\[
 \binom{tN}{s}\binom{ts}{s}(s/N)^{2s}
 \le (16t^2s/N)^s\le 2^{-s}.
\]
We used $\binom xs\le(4x/s)^s$, which follows from
$s^s s!\le (2s)!\le4^s(s!)^2$. The finite sum over $s$ is less than
one.

For the row fix $w$. There are now at most $t(s+1)$ available cells
for $T$ and each target coordinate has at most $s+1$ choices. The
corresponding bound is
\[
 \binom{tN}{s}\binom{t(s+1)}{s}\bigl((s+1)/N\bigr)^{2s}
 \le \left(\frac{16t^2(s+1)^3}{s^2 N}\right)^s
 \le (128t^2s/N)^s\le 2^{-s}.
\]
Summing also over $w$ gives expectation less than $N$. Choose a table
with at most $N$ offending triples $(w,S,T)$, and put one cell from
each such $T$ in $K$. This hits every forbidden test.
\end{proof}

\subsection{Reading the histogram}

For a path or cycle with edge set $G$, let
$M_G=\{i:u_i\in G\}$, including protected cells. Write $m_G(x)$
for the multiplicity of $x$ in the corresponding projection of $M_G$
when $x$ belongs to one of the four blocks. We always have
$|M_G|\le2t$ by summing the degrees in $A$.

A protected label reveals the presence of its edge. For the moment
replace each such reported label by its intended target. The resulting
multigraph has edge multiplicity vector
\begin{equation}\label{eq:replace}
 L_G=\mathbf{1}_G-\sum_{i\in M_G}\mathbf{1}_{u_i}
                    +\sum_{i\in M_G}\mathbf{1}_{v_i}.
\end{equation}
In particular, the report and $M_G$ together recover $G$. Writing
$d_G$ for the original degrees, we have
\begin{equation}\label{eq:balance}
 d_{L_G}(x)=
 \begin{cases}
 d_G(x)-m_G(x)&x\in A\cup B,\\
 d_G(x)+m_G(x)&x\in C\cup D,\\
 d_G(x)&\text{otherwise}.
 \end{cases}
\end{equation}

\begin{proposition}\label{prop:upper}
Suppose $t+3N\le n$.
If $N\ge64t^3$, then $\cmin(n)\le E_n-tN$.
If $N\ge512t^3$, then $\rmin(n)\le E_n-tN+N+n$.
\end{proposition}

\begin{proof}
On the circle take $K=\varnothing$ and use the first table of
Lemma~\ref{lem:random}. If two cycles $G,H$ give the same report, then
their degrees are all two. Equation~\eqref{eq:balance} gives identical
projection multiplicities for $M_G$ and $M_H$. Cancel their common
cells and put
\[
 S=M_G\setminus M_H,\qquad T=M_H\setminus M_G .
\]
They have the same size and identical projections. If nonempty they
satisfy the forbidden inclusions~\eqref{eq:scatter}. Hence $M_G=M_H$ and $G=H$ by
\eqref{eq:replace}. One known successor determines the traversal
around this cycle.

On the row use the second table and give the last player a fresh
symbol for their own name, at a cost of $n$ symbols. Suppose two
reports agree. Both paths end at the same $\ell$. Write $a,b$ for the
respective first names of $G,H$. The protected cells agree and hence
$L_G=L_H$. Since $d_G(x)=2-\ind{x=\ell}-\ind{x=a}$, the balance
equations give
\begin{align}
 m_G(x)+\ind{x=a}&=m_H(x)+\ind{x=b} &&(x\in A\cup B),\label{eq:source}\\
 m_G(x)+\ind{x=b}&=m_H(x)+\ind{x=a} &&(x\in C\cup D).\label{eq:target}
\end{align}
Sum~\eqref{eq:source} over whichever of $A,B$ misses $a$ to obtain
$|M_G|\ge|M_H|$. Interchange the two paths to obtain equality.
Summing the two displayed equations over each block separately now
shows that $a$ and $b$ have identical block memberships.

Define $S,T$ as above. They avoid $K$. For a value that occurs in
$\pr B(T)$ but not in $\pr B(S)$, the multiplicity for $H$ exceeds
that for $G$. By~\eqref{eq:source} this value must be $a$. For $C,D$
the possible extra value is $b$ by~\eqref{eq:target}. Since $a,b$
belong to the same block or both lie outside the blocks, at most
one of these three projections needs an extra value. Take $w$ to
be its index, or any index if none is needed. Nonempty $S,T$ would
give a forbidden test in~\eqref{eq:guard}. Thus $G=H$, and the known last name orients
the path. The construction uses at most $E_n-tN+N+n$ symbols.
\end{proof}

\begin{proof}[Proof of the lower bounds on the savings in Theorem~\ref{th:main}]
On the circle take the largest integer $t$ with $193t^3\le n$ and
put $N=64t^3$. Then $t\ge1$, $t+3N\le n$ and
$n<193(t+1)^3\le1544t^3$. Hence
$n^4\le(300\cdot64t^4)^3$ and the saving is at least $64t^4$.

On the row take the largest $t$ with $1537t^3\le n$ and set
$N=512t^3$. The stated threshold gives $t\ge12$, so $t+3N\le n$ and
$n<1537(t+1)^3\le2000t^3$. Thus
$tN-N-n\ge256t^4$ and $n^4\le(100\cdot256t^4)^3$.
\end{proof}

\subsection{Decoding with a fixed table}\label{sec:decode}

The existence proof leaves open the cost of finding a good table.
Once a table is available, recovery takes polynomial time. In
particular, the decoder need not search over seatings.

Use the raw edge histogram, leaving protected labels unchanged.
Equation~\eqref{eq:balance} then holds with $M_G$ replaced by
$S=M_G\setminus K$. On a circle the degrees are known. On a row try
each possible first name other than the announced last name. Each
trial gives proposed multiplicities on $B,C,D$. Discard negative
values and unequal block totals. Let $s$ be the common total and
discard $s>2t$. For $s=0$ use the empty set. Otherwise let $U$ consist
of all unprotected cells whose three projected values have positive
multiplicity. For a cell $i$ let $h_i\in\{0,1\}^{B\cup C\cup D}$
be the incidence vector of its three values.

\begin{lemma}\label{lem:linear}
In the correct trial with $s>0$, $|U|<2s$. For either construction,
any at most $4t+1$ of the unprotected columns $h_i$ are linearly
independent over $\mathbb Q$.
\end{lemma}

\begin{proof}
Both conditions forbid~\eqref{eq:scatter} for tests avoiding $K$.
If $|U|\ge 2s$, take $s$ cells of $U\setminus S$ as $T$ to contradict
that prohibition. For the second assertion, clear denominators in a
nonzero dependence. Both signs occur, since every column is nonzero
and nonnegative. Every projected value used on one side occurs on the
other. The smaller sign class has size at most $2t$. Take it as $S$
and an equal number of cells of the other sign as $T$. This gives
another forbidden test.
\end{proof}

Reject a trial with $s>0$ and $|U|\ge 2s$. Solve the linear system
with columns $h_i$, $i\in U$, and the proposed multiplicities as
right-hand side. Keep only consistent binary answers. Reverse the
changes in~\eqref{eq:replace} for the indicated unprotected cells and
check directly for the required simple connected cycle or path,
the endpoints, and the original histogram. The correct trial survives,
and Proposition~\ref{prop:upper} ensures uniqueness up to the
orientation already described. There are at most $n$ trials. Each uses
a $0$-$1$ matrix with at most $3N$ rows and fewer than $4t$ columns
when $s>0$. Exact elimination has polynomial bit cost, for example by
the determinant bounds on the minors in fraction-free elimination.

\begin{example}\label{ex:small}
Take $t=N=2$, $n=8$, and index each block by $0,1$.
The following tables are small enough to check directly. A two-digit
entry is the pair of target indices. A star marks a protected cell.
\[
\begin{array}{c|cccc}
 (a,b)&00&01&10&11\\ \hline
 \text{circle}&00&01&11&10\\
 \text{row}&01&00^*&10&00^*
\end{array}
\]
On the circle the triples are $000,011,101,110$. Any two have a
common coordinate, and the other two have the opposite value in that
coordinate. This rules out tests of size two, while the four triples
are distinct. The row table is an illustration of protection. Its
unprotected triples are $001$ and $010$. For a singleton $T$ and
$w=0$ its unique $1$ cannot be supplied by another cell. For $w=1$
no other single cell supplies both zeros. For $|T|=2$, the only
possible $S$ has both triples equal to $100$, which fails for either
choice of $w$. The circle uses $24$ edge labels and the row uses $26$
edge labels plus eight tags. These examples illustrate the projections.
For $n=8$ the simpler circle observation in Section~\ref{sec:intro}
uses only $21$ symbols.
\end{example}

\subsection{A deterministic construction by reusing small tables}\label{sec:uniform}

Finding a full table by the union bound may be expensive. We can
trade some savings for an algorithm which constructs the writing rule
itself in polynomial time.

\begin{theorem}\label{th:uniform}
For both the circle and the row, deterministic polynomial-time
construction and decoding are possible with
\[
              E_n-\Omega\!\left(\frac{n\log n}{\log\log n}\right)
\]
symbols. The time bound is polynomial in the number of names.
\end{theorem}

\begin{proof}
We use the row condition for both geometries. Set $N=512t^3$.
First we construct one table on a group of $b=t+3N$ names in time
$t^{O(t)}$. Let $X$ count the offending triples $(w,S,T)$
in~\eqref{eq:guard} before protection. Lemma~\ref{lem:random} gives
$\mathbb E X<N$. Fill the cells in a fixed order. At each step try
the $N^2$ possible pairs and choose one minimizing the conditional
mean of $X$, breaking ties lexicographically. At least one choice
keeps the mean within the budget $N$, since the old mean is the
average of the new ones. Finally $X\le N$. Protect the least cell
of $T$ in each offending triple.

To evaluate the mean exactly, list the at most
$2tN(tN)^{4t}$ candidate triples and sum their conditional
probabilities. A single test sees at most $4t$ cells in $S\cup T$.
Its probability can be computed by enumerating at most $(N^2)^{4t}$
assignments of the still free cells in that union. The common
denominator $(N^2)^{4t}$ suffices throughout. The integers have
$O(t\log t)$ bits, and even after trying all values at all cells the
cost is $t^{O(t)}$.

Next take $h=\lfloor n/b\rfloor$ disjoint groups of $b$ names.
Use the same table and protected set in each group, translating
indices to actual names. All pairs outside the changes retain their
original labels. In particular a label always identifies whether its
underlying edge meets a given group. For a fixed group restrict the
report to edges meeting that group, retaining all crossing edges.
Every degree used in~\eqref{eq:balance} for this group is unchanged
by the restriction, and no redirection from a different group
contributes. The projection argument of Proposition~\ref{prop:upper}
therefore determines the changed edges separately in each group. On
a row we use one last-name tag globally. In the decoding algorithm
we try a single first name for the whole row, solve one linear system
per group and check the assembled path. This takes polynomial time.

The circle saves $h(tN-|K|)$ labels and the row saves at least
$h(tN-|K|)-n$. If $n\ge b$ and $t\ge18$, then
$h\ge n/(2b)$ and $b\le4N$, so both savings are at least
\[
                h(t-1)N-n \ \ge\ (t-9)n/8 \ \ge\ tn/16 .
\]
Take the largest integer $t$ with $t^t\le n$. For all sufficiently
large $n$ this gives $t\ge18$ and $n\ge b$. Since
$t\log t\le\log n<(t+1)\log(t+1)$, we have
$t=\Theta(\log n/\log\log n)$ and $t^{O(t)}=n^{O(1)}$.
For smaller inputs one can use the original pair protocol.
\end{proof}

The exponent in this running-time estimate is large. The result
gives a uniform algorithm and leaves room for more efficient table
construction.

\section{Exchanges that a successful table forbids}\label{sec:trades}

Fix a proper subset $W\subset V$ with $w=|W|$. We say that $f$
\emph{separates on $W$} if two tours with equal reports must coincide
whenever their successors and predecessors agree at every vertex
outside $W$. A successful table separates on every proper subset,
since there is an outside observer. This formulation will also let us
leave some players completely unrestricted.

\subsection{Completing two partial permutations}

Let $F\subseteq V$ be a nonempty set of free tails. A permutation
is \emph{live} if every cycle meets $F$, equivalently if every
nonempty invariant set meets $F$. Thus fixing the arrows with tails
outside $F$ has closed no cycle. We need to fill exactly the same free
arrows in two different permutations.

\begin{lemma}[Common completion]\label{lem:complete}
Let $p,q$ be live permutations agreeing on $F$ and satisfying
$\sgn p=\sgn q$. They can be changed on $F$ into two tours which
still agree on $F$.
\end{lemma}

\begin{proof}
With one free tail every live permutation is a tour. Otherwise fix
$a\in F$. For $b\in F$, right-multiply both permutations by
$(a\,b)$, with $(a\,a)$ the identity, then freeze the arrow at $a$.

For a single live permutation $p$, forgetting the arrows out of $F$
leaves directed paths, including singleton paths, each ending at a
distinct member of $F$. The initial vertices are exactly the
$p(b)$, $b\in F$. The new arrow $a\to p(b)$ closes a cycle precisely
when $p(b)$ starts the path ending at $a$. Thus at most one $b$ is
bad for $p$, and similarly for $q$.

For $|F|\ge3$ a common good choice exists. For $|F|=2$ each permutation
has a choice producing a tour. All tours have sign $(-1)^{n-1}$,
and the two choices have opposite signs as multipliers. Equal initial
signs therefore force the same good choice. The resulting permutations
have equal signs, agree at $a$ and on $F\setminus\{a\}$, and are live
for the smaller free set. Induction finishes the proof.
\end{proof}

The parity principle is related to factorization of even permutations
into full cycles, as in Bertram~\cite{Bertram}. Indeed, contracting
the fixed paths leaves permutations on the free tails. The proof above
keeps the free arrows explicit.

\paragraph{Short exchanges.}
An arrow set is \emph{short} if it is a vertex-disjoint union of
directed paths of one or two edges. A \emph{trade} in $W$ consists of
two distinct short sets $P,Q$ on $W$ having the same tail set, the same
head set and the same multiset of $f$-symbols. The support consists
of all incident vertices. Common arrows are allowed. If the common
tail set is $X$, the two bijections from $X$ to the head set differ
by a unique permutation $\delta$ of $X$, extended by the identity off
$X$, such that $Q(x)=P(\delta(x))$ on $X$.

\begin{lemma}\label{lem:odd}
If $f$ separates on $W$, every trade in $W$ has $\sgn\delta=-1$.
In particular no two trades in $W$ have disjoint supports.
\end{lemma}

\begin{proof}
Extend $P$ arbitrarily to a permutation $p$ by bijecting the unused
tails and heads. Then $p\delta$ extends $Q$. Both are live for
$F=V\setminus X$ because the fixed paths contain no cycle. They agree
on $F$. If $\delta$ were even, Lemma~\ref{lem:complete} would give
tours realizing the two sides of the trade, with the same remaining
arrows. Their reports agree. All changed arrows have both ends in
$W$, so separation forces the tours to agree, a contradiction.
The union of disjoint trades would be a trade with even relative
permutation.
\end{proof}

\subsection{Pairing equally coloured arrows}

In $\arcs W$, greedily pair distinct arrows of the same symbol that
are not reversals, never using an arrow twice. Stop at a maximal
family. For each pair choose the order
\[
                 (a\to b,\ c\to d)\qquad\text{with }a\ne d.
\]
Such an order exists since the arrows are not reversals. Call the
first arrow red and the second blue. Their colours serve only to
distinguish their roles in the argument. Write $m$ for the number
of pairs. The following two inequalities reduce both alphabet size
and stability to the same count.
\begin{equation}\label{eq:charge}
 w(w-1)\le 2k+2m,\qquad
 w(w-1)+D_W(f)\le 2k+6m .
\end{equation}
Indeed, the unused arrows of any symbol form at most a reversal pair.
For a symbol with no selected pair, the size of its class plus the
number of exceptional entries in that class is at most two. For a
symbol with $j\ge1$ selected pairs, its class has size at most $2j+2$,
so that the sum in question is at most $4j+4\le 2+6j$.
Summing proves~\eqref{eq:charge}.

We split the pairs according to whether they have a common tail,
a common head, or neither. We treat the last case first.

\section{A matching estimate for several columns}\label{sec:packing}

We will use four columns, but the argument works for any number
$r\ge4$. Write $p=r-1$ in this section. Let $\mathcal R$ be a set
of $r$-tuples. For $S\subseteq\mathcal R$ let $C_i(S)$ be its set of
values in column $i$, and let $V(S)$ be their union over the columns.
A \emph{matching} is a subfamily in which distinct tuples have disjoint
sets of values, even across different columns. Repetitions within a
tuple are allowed. A \emph{collision} consists of two distinct matchings
$S,T$ with $C_i(S)=C_i(T)$ in every column. Its support is
$V(S)=V(T)$.

\begin{lemma}\label{lem:four}
Suppose each column of $\mathcal R$ uses at most $w$ different values
and each value occurs at most $d$ times in any one column, with
$0\le d\le w^p$. If no two collisions have disjoint supports, then
\[
              |\mathcal R|^p \le (512r^3)^p w^p d^{p-1}.
\]
In particular, for four columns $|\mathcal R|^3\le32768^3 w^3 d^2$.
\end{lemma}

\begin{proof}
Write $M=|\mathcal R|$. At most $rzd$ tuples meet a set of $z$
values. We record two consequences for any subfamily $\mathcal U$.

\emph{Cleaning.} For any positive integer $h$, we can delete at most
$r^2hd$ tuples from $\mathcal U$ to destroy all collisions between
matchings of size at most $h$. If one such collision exists, delete
all tuples meeting its support, which has size at most $rh$. A
surviving collision would be disjoint from it.

\emph{Counting.} Suppose $\mathcal U$ has no collision of size at
most $h$ and $|\mathcal U|\ge b+r^2hd$, where $b$ is a positive
integer. At least $b^h$ ordered matchings of size $h$ can be built
greedily, since each chosen tuple rules out at most $r^2d$ tuples.
Independently permute the last $p$ columns of each ordered matching.
The resulting arrays are all distinct. Indeed, the column sets
determine the matching, the first column fixes its order and every
other column has distinct entries. Thus
\begin{equation}\label{eq:pack}
 b^h(h!)^p\le\left(\prod_{i=1}^r |C_i(\mathcal U)|\right)^h,
 \qquad
 bh^p\le4^p\prod_{i=1}^r |C_i(\mathcal U)|,
\end{equation}
using $h^h\le 4^h h!$.

We now induct on $d$. The case $d=0$ is immediate. If $d\ge1$
and $M<48r^3 d$, the result follows from $d\le w^p$. Assume
$M\ge48r^3d$. Call a value heavy in a column if it occurs there
more than $d/2$ times. If in each column fewer than $M/(4r)$ tuples
use a heavy value, discard all such tuples. At least $3M/4$ remain
and their maximum column multiplicity is at most $\lfloor d/2\rfloor$.
Induction gives
\[
             (3M/4)^p \le (512r^3)^p w^p (d/2)^{p-1}.
\]
This suffices since $(3/4)^p\ge 2^{1-p}$ for $p\ge3$.

Otherwise fix a column with at least $M/(4r)$ tuples on heavy values.
At most $2M/d$ such values occur. Keep these tuples and take
\[
 h=\left\lfloor\frac{M}{12r^3d}\right\rfloor,\qquad
 b=\left\lfloor\frac{M}{12r}\right\rfloor .
\]
Then $b+2r^2hd\le M/(4r)$, $b\ge M/(16r)$ and $h\ge M/(16r^3d)$.
The last two estimates use $\lfloor x\rfloor\ge3x/4$ for $x\ge4$.
After cleaning we may apply~\eqref{eq:pack} using the smaller set of
values in the chosen column. Hence
\[
 \frac{M}{16r}\,h^p \le bh^p
 \le 4^p\frac{2M}{d}w^p,\qquad
 h^p d\le 32r\cdot 4^p w^p \le 32^p w^p .
\]
Here $32r\le8^{r-1}$ for $r\ge4$. Substituting the lower bound
on $h$ proves the lemma.
\end{proof}

\subsection{An application to regular subhypergraphs}

A hypergraph is \emph{linear} if any two distinct edges meet in at
most one vertex. A $2$-regular subhypergraph is a nonempty set of
edges in which each incident vertex belongs to exactly two edges.

\begin{corollary}\label{cor:regular}
Let $H$ be an $r$-uniform hypergraph on $n$ vertices, $r\ge4$, of
maximum degree at most $d\le n^{r-1}$. If $H$ has no two
vertex-disjoint $2$-regular subhypergraphs, then
\[
       |E(H)|\le 512r^3 n\, d^{1-1/(r-1)}.
\]
In particular, if $H$ is linear, then $|E(H)|\le 512r^3 n^{2-1/(r-1)}$.
\end{corollary}

\begin{proof}
Order the vertices of each edge arbitrarily, once and for all. The
resulting tuples have column multiplicity at most $d$. A collision
gives distinct matchings on the same vertex set. Their symmetric
difference is nonempty and $2$-regular, since every vertex on a
common edge disappears, while each remaining vertex lies on one edge
from each matching. Two collisions with disjoint supports would give
two vertex-disjoint $2$-regular subhypergraphs. Apply
Lemma~\ref{lem:four} with $w=n$. In a linear hypergraph the edges
through a vertex are otherwise disjoint, so we can take $d=n$.
\end{proof}

For the problem of forbidding even one $2$-regular subhypergraph in
a linear $r$-graph, this removes the logarithmic factor from the
specialization of \cite[Theorem~1.3]{JST} to regularity two and
uniformity $r\ge4$. It leaves a gap to the lower bound of order
$n^{2-2/(r-1)}$ there. The symmetric-difference step is classical
\cite{MV,DH}. The point in the estimate is the induction on the
maximum column multiplicity, which avoids selecting a single degree
range at a logarithmic cost.

\subsection{Application to the writing table}

\begin{lemma}\label{lem:ordinary}
If $f$ separates on $W$, at most $32768\,w^{5/3}$ selected pairs
have neither a common tail nor a common head.
\end{lemma}

\begin{proof}
Make the quadruple $(a,b,c,d)$ for each such pair. We have
$a\ne b$, $c\ne d$, $a\ne c$, $b\ne d$ and $a\ne d$.
The equality $b=c$ is possible. Each value occurs in a given column
at most $w$ times because no arrow is used twice.

A collision $S,T$ produces the two arrow sets
\[
 P=\operatorname{red}(S)\cup\operatorname{blue}(T),\qquad
 Q=\operatorname{red}(T)\cup\operatorname{blue}(S).
\]
To check the path condition, observe that whenever two positions must
differ within a quadruple, the corresponding column sets of a matching
are disjoint. This follows from disjointness across distinct
quadruples. As the column sets agree between $S,T$, the tails in
each arrow set are all distinct and so are the heads. Red tails
cannot be heads and blue heads cannot be tails. Thus only a red
arrow followed by a blue arrow can make a path of length two.

Both sides have the same tail and head sets and the same symbol
counts, including any contributions from $S\cap T$. They differ
since the red arrows distinguish quadruples and no red arrow occurs
among the blue arrows. Hence they give a trade on $V(S)$. By
Lemma~\ref{lem:odd} there cannot be two collisions with disjoint
supports. Lemma~\ref{lem:four} with $d=w$ gives the claim.
\end{proof}

\section{Shared endpoints and stability}\label{sec:fan}

\begin{lemma}\label{lem:fan}
If $f$ separates on $W$, at most $36w^{3/2}$ selected pairs have
a common tail. The same estimate holds for pairs with a common head.
\end{lemma}

\begin{proof}
First consider common tails. If there is a trade on at most eight
vertices, remove its support from $W$ and discard all pairs meeting
that support. Lemma~\ref{lem:odd} ensures that no trade on at most
eight vertices remains. The same conclusion holds without deletion
if there was no such trade. Each of the four positions has
multiplicity at most $w$ for any fixed value, so the cost is at most
$32w$ pairs.

Write the remaining $M$ pairs as triples $(x,a,b)$ with distinct
entries and $f(x,a)=f(x,b)$. Each of $(x,a)$ and $(x,b)$ determines
the triple. So does $(a,b)$, for if two different tails $x,y$ used
these same two heads, exchanging the heads of $x\to a,y\to b$
would give a trade on four vertices.

Count ordered pairs of triples of the form
\[
                    (x,a,b),\quad (y,a,c).
\]
If $w=0$ the claim is immediate. Otherwise Cauchy--Schwarz gives
at least $M^2/w$ such pairs by summing the squared frequencies of
$a$. Discard equal triples and pairs with $x=c$ or $y=b$.
For fixed first triple there is at most one second triple in each
discarded case, by uniqueness from $(a,c)$ or $(y,a)$. At most
$3M$ pairs are lost. In every remaining pair, $b,a,c,x,y$ are
five distinct vertices.

Fix the ordered outer heads $(b,c)$. We claim that the sets
$\{x,a,y\}$ arising from the remaining pairs intersect pairwise.
Indeed, a disjoint second set $\{u,t,v\}$ gives the two pairs of
triples $(x,a,b),(y,a,c)$ and $(u,t,b),(v,t,c)$.
The following change preserves each tail's symbol.
\[
\begin{array}{c|cccc}
 \text{tail} & x& y&u&v\\ \hline
 \text{old head} & b&a&t&c\\
 \text{new head} & a&c&b&t
\end{array}
\]
The four heads are distinct and disjoint from the four tails.
This is a forbidden trade on eight vertices.

For fixed $b,c$, each of the three positions $x,a,y$ determines
the whole pair of triples. Knowing $a$ suffices by uniqueness from
the two heads. Knowing $x$ gives the first triple via $(x,b)$,
and knowing $y$ gives the second via $(y,c)$. Fix one of the
intersecting sets. Every other pair, and the fixed one itself,
has one of three positions equal to one of its three values. There
are therefore at most nine pairs for each $(b,c)$. This yields
\[
                 M^2/w\le9w^2+3M\le12w^2,
\]
where $M\le w^2$ by uniqueness from $(x,a)$. Adding back $32w$ gives
the asserted bound.

For a common head reverse all arrows and transpose the table.
The resulting table separates on $W$ since its report on $p$ is the
original report on $p^{-1}$. This reduces the claim to the case
just proved.
\end{proof}

The last argument resembles a rainbow four-cycle count in a properly
edge-coloured graph~\cite{KMSV}. In the auxiliary bipartite graph the edge
from the first copy of $a$ to the second copy of $b$ has colour $x$. A tail name can also occur as
a head elsewhere, which is why the exclusions $x=c$, $y=b$ and the
intersection test above are needed.

\begin{proposition}[Local stability]\label{prop:local}
If $f$ separates on $W\subsetneq V$, there is an integer
$0\le m\le98304 w^{5/3}$ with
\[
 E_w\le k+m,\qquad 2E_w+D_W(f)\le 2k+6m .
\]
\end{proposition}
\begin{proof}
Use the maximal pairing in Section~\ref{sec:trades}. By
Lemmas~\ref{lem:ordinary} and~\ref{lem:fan} its size is at most
$32768w^{5/3}+72w^{3/2}\le98304 w^{5/3}$. We use a common, loose
constant for the three types to match the integer formalization.
Now apply~\eqref{eq:charge}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:stability} and the converse bounds in Theorem~\ref{th:main}]
A winning row rule implies that $f$ wins on circles. Given two
tours satisfying the hypotheses of~\eqref{eq:win}, cut each just
after $o$. The removed symbol is the same, the replacement symbol
$g(o,p^{-1}(o))$ is the same and $o$ has the same row view. Row
success gives equality of the tours.

In either setting remove one observer from $V$ to form $W$. Apply
Proposition~\ref{prop:local} with $w=n-1$. Restoring the observer adds
$2w$ entries. Each added entry can itself be exceptional and can
spoil at most two previously nonexceptional entries, the reversal
pair of its symbol. Hence $D_V(f)\le D_W(f)+6w$. Since $E_n=E_w+w$,
this proves both stability inequalities. In particular
$E_n-k\le n-1+98304(n-1)^{5/3}\le98305 n^{5/3}$.
\end{proof}

\section{Choosing a side and removing a player}\label{sec:sides}

\subsection{Which choices of side are feasible?}

On a circle prescribe disjoint sets $L,R$ of names who must use
only the left or only the right neighbour, respectively, in addition
to their own name. Other writers may use both neighbours. Each
decoder still sees both.

\begin{theorem}\label{th:sides}
For $n\ge7$ a successful protocol with some finite alphabet exists
exactly when $\min(|L|,|R|)\le2$. For $3\le n\le6$ every prescription
is feasible. In every feasible case $n^2$ symbols suffice.
\end{theorem}

\begin{proof}
Suppose $n\ge7$ and choose three names from each side. Rename them
$1,3,5$ on the left and $2,4,6$ on the right. Write the other names
in a fixed nonempty list $Z$. Consider the two circles
\[
        (Z,1,2,3,4,5,6),\qquad (Z,1,4,5,2,3,6).
\]
Only the successors of $1,3,5$ and the predecessors of $2,4,6$
have changed. None of the six writers uses its changed input.
Everyone else has the same view. A player from $Z$ therefore fails.
This is a concrete instance of the three-arrow switch obtained in
Lean by Lemma~\ref{lem:complete}.

Conversely, assign all flexible writers to the larger side.
Each player sends the ordered pair of their name and the neighbour
on the assigned side. If at most two players read left, equality
of the reports fixes all but at most two successors. Two tours agreeing
there must coincide, because a nonidentity permutation supported on
at most two names is a transposition, whereas the relative permutation
of two tours is even. If at most two read right, use predecessors.
For $n\le6$, fix the observer. Among the other at most five players,
one side has at most two members. The observer already knows both
of their own neighbours, so the same parity argument applies.
\end{proof}

\begin{corollary}\label{cor:mixed}
For $n\ge7$ every successful protocol with the above prescription
has a subset $W$ of one side with $|W|\ge |L|+|R|-2$ on which the
corresponding one-sided table satisfies Proposition~\ref{prop:local}.
If $L\cup R=V$, then
\[
                  E_n\le k+2n+98304 n^{5/3}.
\]
If $n-|L|-|R|=o(n)$, then $k\ge (1/2-o(1))n^2$.
\end{corollary}

\begin{proof}
By Theorem~\ref{th:sides} take the larger side, removing one observer
if this side is all of $V$. Reflect both tours if necessary to make
this the right side. Extend its table arbitrarily to other names.
When both neighbours at every outsider agree, their actual reports
match individually, and so do their contributions to the extended
table. Equality of the extended reports therefore implies equality
of the actual reports. Any outsider can now apply the success
condition. Thus the table separates on $W$, and the conclusions
follow from $E_n-E_{|W|}\le n(n-|W|)$.
\end{proof}

\subsection{Contraction}

\begin{proposition}\label{prop:mono}
For $n\ge3$,
$\cmin(n)\le\cmin(n+1)$ and $\rmin(n)\le\rmin(n+1)$.
A winning two-sided circle rule on $n+1$ names also yields one on $n$
names with the same alphabet if some player's output is constant
over all left neighbours for a particular right neighbour.
\end{proposition}

\begin{proof}
Call the two specified names $a$ and $*$. In every smaller seating
insert $*$ immediately after $a$. The enlarged player $a$ sends a
known constant symbol. The actual $a$ instead sends the symbol of
$*$, whose left neighbour is $a$ and whose right neighbour is the
former successor of $a$. All other players simulate their own enlarged
views, replacing a left neighbour $a$ by $*$. The inserted symbol
of $a$ is the only difference between the two reports. Each observer,
including $a$, can compute the enlarged view of their original name.
Adding the constant symbol and applying the enlarged decoder recovers
the order, from which $*$ is deleted. A table entry at an impossible
view can always be assigned the same constant.

For right-writing rules the simulation preserves the restriction.
In the circle and at nonlast positions of the row the shortened table
is $f'(x,y)=f(\tau(x),y)$, where $\tau(a)=*$ and $\tau(x)=x$ otherwise.
If the smaller row ends in $a$, the new final player $*$ writes
$g(*,a)$, and this is the actual last slip of $a$. Otherwise the last
player $x$ with left neighbour $y$ writes $g(x,\tau(y))$. These
form a permitted final rule also when $a$ was first or penultimate.
\end{proof}

\section{Verification and open ends}\label{sec:formal}

The accompanying development uses Lean~4.33.1~\cite{Lean} and
Mathlib~\cite{Mathlib}. The file \lit{OneSided.lean} imports Mathlib
only. A tour is a permutation with one cycle on the whole name set.
The predicates \lit{Wins} and \lit{WinsRow} express injectivity
conditional on one local view. The row construction satisfies the
stronger predicate \lit{FullRow}. All names below are in the
\lit{Slips} namespace.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declarations\\
\midrule
Theorem~\ref{th:main} & \texttt{circle\_savings}, \texttt{row\_savings}\\
Theorem~\ref{th:stability} and Proposition~\ref{prop:local}
  & \texttt{circle\_stability}, \texttt{WinsRow.circle}, \texttt{stability}\\
Lemma~\ref{lem:random} & \texttt{scatter\_exists}, \texttt{Repair.choose\_guard}\\
Proposition~\ref{prop:upper} & \texttt{compression}, \texttt{row\_compression}\\
Lemma~\ref{lem:linear} & \texttt{Readout.candidates}, \texttt{Readout.independent}\\
Theorem~\ref{th:uniform} (finite steps) & \texttt{Fill.step}, \texttt{repeated\_table}, \texttt{block\_saving}\\
Lemmas~\ref{lem:complete} and~\ref{lem:odd}
   & \texttt{common\_completion}, \texttt{Trade.odd}, \texttt{no\_two}\\
Lemma~\ref{lem:four} and Corollary~\ref{cor:regular}
   & \texttt{sparse\_power}, \texttt{Uniform.regular\_bound}, \texttt{Uniform.linear\_bound}\\
Lemmas~\ref{lem:ordinary} and~\ref{lem:fan}
   & \texttt{straight\_bound}, \texttt{Fan.bound}, \texttt{Matching.bound}\\
Theorem~\ref{th:sides} & \texttt{minority}, \texttt{directions\_iff}, \texttt{small\_wins}\\
Corollary~\ref{cor:mixed} & \texttt{mixed\_stability}, \texttt{mixed\_bound}\\
Proposition~\ref{prop:mono} & \texttt{remove\_circle}, \texttt{remove\_row}, \texttt{Insert.contract}\\
\bottomrule
\end{tabular}
\end{center}

The extrema are stated as least feasible integers. The inequalities
use integer powers, for instance $n^4\le(300\Delta_C)^3$.
The linear independence check proves triviality of the integer
kernel. For Theorem~\ref{th:uniform} Lean checks the conditional
budget step, the protection argument, uniqueness for disjoint copies
and the saving $tn/16$. Clearing denominators, the algorithmic
running times, the passage
to asymptotic notation and the observations about labelled seats are
paper arguments. The formal development does not depend on an
external search or on the example programs.

The directory \lit{anc} contains the pinned manifest, toolchain and
verification scripts. From that directory, with elan and Python
3.10 or later installed, run
\begin{quote}\small\ttfamily
lake exe cache get\\
lake env python -B verify.py
\end{quote}
\paragraph{Checks.}
The script reads the dependency reports for 244 named theorems and
runs \lit{leanchecker} on the new declarations against their imports.
The only reported axioms are \lit{propext}, \lit{Classical.choice}
and \lit{Quot.sound}. The separate command
\lit{python -B examples.py} checks Example~\ref{ex:small} by exact
linear decoding of all $7!$ oriented circles and all $8!$ rows.
It also tests the direction threshold up to seven names and the
constant-slip identities on seven names. A further check constructs
a small table by conditional means and tests two copies on 23 names.
The example programs use only the Python standard library. Their
enumerations do not enter any proof in Lean.

\newpage
\paragraph{Questions.}
What is the order of the savings between $n^{4/3}$ and $n^{5/3}$?
Can a deterministic polynomial-time algorithm attain savings of
order $n^{4/3}$? Finally, can a positive proportion of two-sided
writers reduce the leading constant below $1/2$? The general leading
constant and unrestricted monotonicity questions of~\cite{KK} remain
outside the conclusions of this paper.

\paragraph{AI disclosure.}
OpenAI Codex was used under the contributor's direction for the
literature search, mathematical development, Lean proofs, software
and writing of this manuscript. The work is predominantly AI-generated.
The mechanical checks described above do not establish priority or
certify the correspondence of the formal statements with the intended
problem. No human verification of the arguments is claimed.

\end{document}